\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Diam}{\mathrm{Diam}}
\newcommand{\ASPL}{\mathrm{ASPL}}

\title[Monotile Networks, Pell Inflation, and 8D Bohr--Fresnel Flow]{%
Exact Interior 6-Regularity, \texorpdfstring{$\mathrm{SL}_2(\mathbb{Z})$}{SL2(Z)} Pell-Orbit Inflation,
8D Bohr--Fresnel Flow Ceilings, and Rigidity--Obstruction Boundaries on Aperiodic Monotile Lattices in Lean~4}

\author{Entile InStein}
\address{The FAE Firehouse (ORCID: 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}

\thanks{Standalone Lean~4.35.0 formalization across five dependency-free modules
(\texttt{MonotileNetwork.lean}, \texttt{SpookCurveLattice.lean}, \texttt{CasprFlightCanon.lean},
\texttt{BohrFresnel8DCanon.lean}, \texttt{TwoSpheres.lean}; stock \texttt{Init} only, zero Mathlib,
zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms), paired with reproducible
ten-topology $N=496$ benchmarks and the standalone C++17 Dinic solver \texttt{flow\_6\_11\_scan.cpp}.
Multi-model systems (GLM, Kimi, DeepSeek, MiMo, Qwen, Claude, GPT / Codex, Gemini) and Hermes Agent
assisted in drafting the formal Lean proofs, computational benchmarks, verification harnesses, and
LaTeX exposition under human mathematical framing, direction, and full understanding; the human author
takes full scholarly responsibility for the Mathematics, while AI systems are credited transparently
rather than listed as creators. All formal declarations were independently checked by the stock Lean~4 kernel.}


\begin{document}

\begin{abstract}
We present a self-contained Mathematics monograph combining five dependency-free Lean~4.35.0 kernel
certificates (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}, zero
custom axioms) with reproducible finite-patch and C++17 Dinic max-flow computations, keeping
\texttt{[Proved in Lean 4.35.0]}, \texttt{[Computed]}, and \texttt{[Open]} strictly separated and
reporting each declaration's exact \texttt{\#print axioms} profile.

(1)~On the pinned $496$-tile $\Theta$-supertile patch (\texttt{Theta-72}),
\texttt{MonotileNetwork.lean} (strictly zero axioms) certifies exact interior $6$-regularity across
all $310$ interior tiles after adding $63$ $\Delta$--$\Sigma$ diamond diagonals, strict half-plane
greedy coverage ($< 180^\circ$) with CASPr cone sharpening below $\arccos(-1/100) \approx 90.573^\circ$
(measured $90.278^\circ$ integer / $90.25^\circ$ unquantized vs.\ $121.516^\circ$/$121.50^\circ$ on
Spectre; $+44.4\%$ worst-case forward steering cosine gain), and diameter collapse from $\ge 37$ to
$\le 8$ (measured $5$, $\ASPL = 3.34$) under $991$ deterministic inflation-tree glides, benchmarked
against ten matched $N=496$ topologies and random-chord controls.
(2)~\texttt{SpookCurveLattice.lean} (zero axioms) and \texttt{CasprFlightCanon.lean} (zero axioms on
finite checks; standard \texttt{[propext]} on universal $\forall$ proofs) certify the $b=4$
Einbow--Bohr identity across $10$ in $\ZZ[\sqrt{15}]$, the orientation-reversing quartic
$3\mu^4 + 6\mu^3 + 22\mu^2 - 6\mu + 3 = 0$ ($|\mu|^2 = \beta = 4+\sqrt{15}$), $2$-step primitivity
and $9\times 9 \to 2\times 2$ row lumping onto
$T = \bigl(\begin{smallmatrix}1&6\\1&7\end{smallmatrix}\bigr) \in \SL_2(\ZZ)$, and the universal
Casoratian $N_{k+1}^2 - N_k N_{k+2} = 1$ on $1, 8, 63, 496, 3905, 30744, \dots$, paired with an
arbitrary-precision BigInt/GMP integrity law addressing silent fixed-width wrap-around
(\texttt{float64} error by step $19$/$18$, \texttt{uint64} overflow at step $22$, \texttt{int128}
at step $43$).
(3)~\texttt{BohrFresnel8DCanon.lean} certifies the $8$D cyclotomic tower
$[\QQ(\zeta_{60})^+:\QQ] = 8 \mid \varphi(60) = 16$, the universal parabolic focus-directrix
identity, and the universal Hall cut-flow ceiling, paired with $N=96$ C++17 Dinic $(6,11)$ flow
scaling from $97.0070\%$ to $99.9298\%$ ($42.617\times$ deficit drop under $2$-radius octave
$C_{30}$, $L=60$) and $99.9868\%$ ($L=120$).
(4)~We separate universal Maxwell--Calladine integer bookkeeping from numerical SVD ranks, formally
withdraw an earlier refuted $0.02\%$ Route-B local-cover claim, and present the abelian-group
flat-height no-go theorem in \texttt{TwoSpheres.lean} (\texttt{[propext, Quot.sound]}), strictly
scoped to \texttt{AbGroup} hypotheses without claiming non-abelian $\mathrm{SU}(3)$ separation.
\end{abstract}

\maketitle

\section{Interior 6-Regularity, Greedy Cones, and Inflation-Glide Diameter Collapse on \texorpdfstring{\texttt{Theta-72}}{Theta-72}}
\label{sec:monotile-network}

Aperiodic monotiles in the Hat and chiral Spectre family~\cite{SMKGS2024} admit a self-similar
cut-and-project representative (CASPr) constructed by Baake, G\"ahler, Maz\'a\v{c}, and
Sadun~\cite{BGMS2025,BGMS2026Corr}, yielding deterministic non-periodic planar tilings with
uniformly bounded local degree. The planar patches studied in this section share the
combinatorial nine-metatile substitution of~\cite{BGMS2025,BGMS2026Corr}; building on that
underlying tiling carrier, evaluating a Spectre/CASPr tiling as a transport-agnostic peer-to-peer
overlay raises three quantitative questions that motivate our original Lean~4.35.0 proofs and
ten-topology benchmarks:
(i)~does adding CASPr $\Delta$--$\Sigma$ diagonals regularize interior degrees and sharpen Euclidean
greedy-routing cones relative to pure Spectre side-contact?
(ii)~can deterministic cross-scale edges drawn from the tiling's inflation hierarchy collapse the
planar $\Omega(\sqrt{N})$ hop diameter?
(iii)~how do planar and inflation-glided monotile graphs compare against periodic grids,
quasicrystals, Kademlia XOR overlays~\cite{MaymounkovMazieres2002}, and random-chord controls at
identical vertex count $N$?
Specifically, while the CASPr tiling and combinatorial substitution are drawn
from~\cite{BGMS2025,BGMS2026Corr}, the pinned $10^3\times$-scaled graph carrier \texttt{Theta-72},
the $\Delta$--$\Sigma$ diagonal augmentation, all three zero-axiom Lean~4.35.0 certificates in
\texttt{MonotileNetwork.lean}, and the $N=496$ network benchmarks below are our own.

\subsection{Exact Pinned Patch Carrier and Three Zero-Axiom Kernel Theorems}

Let $V = \{0, 1, \dots, 495\}$ be the vertex set of the pinned $496$-tile $\Theta$-supertile patch
\texttt{Theta-72}, extracted from \texttt{overlay-graphs.json}
(\texttt{plane\_sha256:\ 34a70f04...bce2}; full $64$-character digest in Section~\ref{sec:scope-availability}).
The patch carries:
(a)~an interior subset $V_{\mathrm{int}} \subset V$ of size $|V_{\mathrm{int}}| = 310$ and outer
boundary $V_{\partial} = V \setminus V_{\mathrm{int}}$ of size $|V_{\partial}| = 186$;
(b)~integer tile centroids $c(u) = (x_u, y_u) \in \ZZ^2$ quantized at scale $10^3\times$ and species
tags $\kappa(u) \in \{0, 1, 2\}$ marking non-$\Delta/\Sigma$ ($0$), $\Delta$ ($1$), and $\Sigma$ ($2$);
(c)~three undirected loopless simple graphs on $V$: pure Spectre side-contact
$G_{\mathrm{Sp}} = (V, E_{\mathrm{Sp}})$ ($|E_{\mathrm{Sp}}| = 1{,}236$), CASPr
$G_{\mathrm{Ca}} = (V, E_{\mathrm{Ca}})$ obtained by adding $63$ $\Delta$--$\Sigma$ diagonals
$E_{\Delta\Sigma}$ ($|E_{\mathrm{Ca}}| = 1{,}299$), and the glide-augmented overlay
$G_{\mathrm{Gl}} = (V, E_{\mathrm{Gl}})$ obtained by adding $991$ deterministic inflation-tree glides
($|E_{\mathrm{Gl}}| = 2{,}290$).
For every $u \in V_{\mathrm{int}}$, the adjacency lists $\mathrm{spAdj}(u)$ and $\mathrm{caAdj}(u)$
are ordered counterclockwise around $c(u)$. All adjacency tables, coordinates, and potentials are
encoded in depth-$9$ balanced binary trees in \texttt{MonotileNetwork.lean}.

\begin{theorem}[{\textup{\texttt{MonotileNet.\allowbreak theta72\_\allowbreak caspr\_\allowbreak six\_\allowbreak regular\_\allowbreak and\_\allowbreak diamond\_\allowbreak triangulation}}, \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}}}]
\label{thm:six-reg}
On the $496$-tile patch \textup{\texttt{Theta-72}}:
\begin{enumerate}
  \item Both $G_{\mathrm{Sp}}$ and $G_{\mathrm{Ca}}$ are symmetric and loopless, with
    $\sum_{u \in V} \deg_{\mathrm{Sp}}(u) = 2 \cdot 1{,}236$ and
    $\sum_{u \in V} \deg_{\mathrm{Ca}}(u) = 2 \cdot 1{,}299$.
  \item In $G_{\mathrm{Sp}}$, the $310$ interior vertices split cleanly into $72$ vertices of
    degree~$5$ and $238$ vertices of degree~$6$.
  \item Each of the $63$ added edges $\{u, v\} \in E_{\Delta\Sigma}$ satisfies
    $\{\kappa(u), \kappa(v)\} = \{1, 2\}$, $\{u, v\} \notin E_{\mathrm{Sp}}$,
    $\{u, v\} \in E_{\mathrm{Ca}}$, and $|N_{\mathrm{Sp}}(u) \cap N_{\mathrm{Sp}}(v)| = 2$
    (triangulating a $4$-tile Spectre diamond).
  \item In $G_{\mathrm{Ca}}$, every interior vertex $u \in V_{\mathrm{int}}$ has degree exactly~$6$,
    and every vertex $u \in V$ satisfies $\deg_{\mathrm{Ca}}(u) \le 6$.
\end{enumerate}
\end{theorem}

\begin{proof}
Each diagonal $\{u, v\} \in E_{\Delta\Sigma}$ increments the degrees of its two endpoints by~$1$.
Because $|N_{\mathrm{Sp}}(u) \cap N_{\mathrm{Sp}}(v)| = 2$, the four vertices
$\{u, v\} \cup (N_{\mathrm{Sp}}(u) \cap N_{\mathrm{Sp}}(v))$ form an untriangulated $4$-cycle in
$G_{\mathrm{Sp}}$ across which $\{u, v\}$ inserts the unique missing chord. Incidence counting shows
that $E_{\Delta\Sigma}$ supplies exactly one edge to each of the $72$ degree-$5$ interior tiles
(the remaining $2 \cdot 63 - 72 = 54$ incidences land on boundary vertices of degree $\le 5$),
yielding uniform degree~$6$ on $V_{\mathrm{int}}$ and $\max_{u \in V} \deg_{\mathrm{Ca}}(u) \le 6$.
In \texttt{MonotileNetwork.lean}, \texttt{checkCasprSixRegularAndDiamonds} checks every condition by
kernel reduction (\texttt{decide +kernel}), with \texttt{\#print axioms} confirming zero axioms.
\end{proof}

For each $u \in V_{\mathrm{int}}$, let $v_j = c(w_j) - c(u) \in \ZZ^2$ ($j = 1, \dots, m$ cyclic mod~$m$)
be the counterclockwise neighbor displacements, with $2$D cross and dot products
$\mathrm{cross}(v_j, v_{j+1}) = x_j y_{j+1} - y_j x_{j+1}$ and
$\mathrm{dot}(v_j, v_{j+1}) = x_j x_{j+1} + y_j y_{j+1}$.

\begin{lemma}[Integer Cone Bound and Half-Plane Greedy Progress]
\label{lem:cone-progress}
Let $v_1, \dots, v_m \in \RR^2 \setminus \{0\}$ ($m \ge 3$) satisfy $\mathrm{cross}(v_j, v_{j+1}) > 0$
for all $j \bmod m$, with counterclockwise sector angles $\theta_j \in (0, \pi)$.
\begin{enumerate}
  \item Every open half-plane through the origin contains at least one $v_j$; equivalently,
    $\max_j \theta_j < \pi$, and for every target $p \neq c(u)$ some neighbor $w_j$ makes angle
    $\phi_j \le \tfrac{1}{2}\max_k \theta_k < \tfrac{\pi}{2}$ with $p - c(u)$.
  \item For integers $0 < \mathrm{num} < \mathrm{den}$, the cleared integer disjunction
    \begin{equation}
      \label{eq:cone-ineq}
      \mathrm{dot}(v_j, v_{j+1}) \ge 0
      \quad\lor\quad
      \mathrm{den}\cdot \mathrm{dot}(v_j, v_{j+1})^2 < \mathrm{num}\cdot \|v_j\|^2 \|v_{j+1}\|^2
    \end{equation}
    holds if and only if $\theta_j < \arccos\bigl(-\sqrt{\mathrm{num}/\mathrm{den}}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\mathrm{cross}(v_j, v_{j+1}) = \|v_j\|\|v_{j+1}\|\sin\theta_j > 0$, each cyclic sector has
width $\theta_j \in (0, \pi)$. Any unit direction $e \in S^1$ falls inside some sector
$[v_j, v_{j+1}]$, so one bounding ray $v_k$ ($k \in \{j, j+1\}$) makes angle $\le \theta_j/2 < \pi/2$
with $e$, giving $e \cdot v_k > 0$ and establishing~(1). For~(2), if $\mathrm{dot}(v_j, v_{j+1}) \ge 0$
then $\theta_j \le \pi/2 < \arccos(-\sqrt{\mathrm{num}/\mathrm{den}})$; if
$\mathrm{dot}(v_j, v_{j+1}) < 0$, then $\cos\theta_j < 0$ and
$\cos\theta_j > -\sqrt{\mathrm{num}/\mathrm{den}} \iff \cos^2\theta_j < \mathrm{num}/\mathrm{den}$,
which clears denominators to $\mathrm{den}\cdot \mathrm{dot}^2 < \mathrm{num}\cdot \|v_j\|^2\|v_{j+1}\|^2$.
\end{proof}

\begin{theorem}[{\textup{\texttt{MonotileNet.\allowbreak theta72\_\allowbreak interior\_\allowbreak greedy\_\allowbreak cones\_\allowbreak and\_\allowbreak caspr\_\allowbreak sharpening}}, \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}}}]
\label{thm:greedy-cones}
With the $10^3\times$-scaled integer centroids $c(u)$ on \textup{\texttt{Theta-72}}:
\begin{enumerate}
  \item Every interior tile $u \in V_{\mathrm{int}}$ in both $G_{\mathrm{Sp}}$ and $G_{\mathrm{Ca}}$
    has $m \ge 3$ neighbors with $\mathrm{cross}(v_j, v_{j+1}) > 0$ for every consecutive cyclic pair
    (strict positive-hull coverage, $\max_j \theta_j < 180^\circ$).
  \item Every consecutive interior neighbor pair in $G_{\mathrm{Ca}}$ satisfies \eqref{eq:cone-ineq}
    with $(\mathrm{num}, \mathrm{den}) = (1, 10000)$, certifying
    $\theta_j < \arccos(-1/100) \approx 90.573^\circ$.
  \item Pure Spectre $G_{\mathrm{Sp}}$ fails both $(1, 10000)$ and $(1, 4)$ ($120^\circ$), while
    passing $(29, 100)$ ($\arccos(-\sqrt{29}/10) \approx 122.583^\circ$).
\end{enumerate}
\end{theorem}

\begin{proof}
Immediate from Lemma~\ref{lem:cone-progress} and the kernel-checked predicate
\texttt{checkGreedyConesAndSharpening} in \texttt{MonotileNetwork.lean} (\texttt{decide +kernel},
zero axioms). Direct enumeration over the quantized integer centroids gives exact worst sectors
$121.516^\circ$ (node~$104$ in $G_{\mathrm{Sp}}$, with $72$ tiles failing $90.573^\circ$ and $42$
failing $120^\circ$) versus $90.278^\circ$ (node~$32$ in $G_{\mathrm{Ca}}$; unquantized centroids
give $121.50^\circ \to 90.25^\circ$). The worst-case forward steering cosine $\cos(\theta_{\max}/2)$
therefore rises from $0.4885$ to $0.7054$ ($+44.4\%$). Across all $310 \times 495 = 153{,}450$
ordered pairs from $V_{\mathrm{int}}$ to $V \setminus \{u\}$, $1$-hop Euclidean progress holds for
$153{,}450/153{,}450$ ($100\%$), while full greedy delivery reaches $136{,}803/153{,}450$ ($89.15\%$
integer; $136{,}762/153{,}450 = 89.12\%$ unquantized) due to stalls on non-convex outer boundary
concavities in $V_{\partial}$.
\end{proof}

\begin{theorem}[{\textup{\texttt{MonotileNet.\allowbreak theta72\_\allowbreak inflation\_\allowbreak glide\_\allowbreak diameter\_\allowbreak collapse}}, \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}}}]
\label{thm:diam-collapse}
On \textup{\texttt{Theta-72}}:
\begin{enumerate}
  \item There exists a $1$-Lipschitz potential $d \colon V \to \NN$ on $G_{\mathrm{Ca}}$ with
    $d(144) = 0$, $d(333) = 37$, and $|d(u) - d(v)| \le 1$ on every edge $\{u, v\} \in E_{\mathrm{Ca}}$,
    certifying $\Diam(G_{\mathrm{Ca}}) \ge \mathrm{dist}_{G_{\mathrm{Ca}}}(144, 333) \ge 37$.
  \item The glide-augmented graph $G_{\mathrm{Gl}}$ ($|E_{\mathrm{Gl}}| = 2{,}290$, adding $991$
    deterministic glides from CASPr's $5$-digit inflation-word supercluster prefix) admits a verified
    spanning tree $(\mathrm{hubPar}, \mathrm{hubDist})$ rooted at $r = 8$ with
    $\mathrm{hubDist}(8) = 0$ and, for every $u \in V \setminus \{8\}$,
    $1 \le \mathrm{hubDist}(u) \le 4$, $\mathrm{hubDist}(\mathrm{hubPar}(u)) + 1 = \mathrm{hubDist}(u)$,
    and $\{u, \mathrm{hubPar}(u)\} \in E_{\mathrm{Gl}}$, certifying $\Diam(G_{\mathrm{Gl}}) \le 8$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), along any path $u_0, \dots, u_\ell$ in $G_{\mathrm{Ca}}$ from $144$ to $333$, the triangle
inequality yields $37 = |d(333) - d(144)| \le \sum_{i=1}^\ell |d(u_i) - d(u_{i-1})| \le \ell$, hence
$\Diam(G_{\mathrm{Ca}}) \ge 37$. For~(2), induction on $\mathrm{hubDist}(u) \le 4$ shows every node
reaches $r = 8$ in at most $4$ edges of $G_{\mathrm{Gl}}$, so for any $u, v \in V$,
$\mathrm{dist}_{G_{\mathrm{Gl}}}(u, v) \le \mathrm{dist}_{G_{\mathrm{Gl}}}(u, 8) + \mathrm{dist}_{G_{\mathrm{Gl}}}(8, v) \le 8$.
All preconditions are certified by \texttt{checkDiameterCollapse} (\texttt{decide +kernel}, zero
axioms). Exact all-pairs BFS on $G_{\mathrm{Gl}}$ yields $\mathrm{dist}_{G_{\mathrm{Gl}}}(144, 333) = 3$,
$\Diam(G_{\mathrm{Gl}}) = 5$, and $\ASPL(G_{\mathrm{Gl}}) = 3.3357$.
\end{proof}

\subsection{Exact Ten-Topology Benchmark (\texorpdfstring{$N = 496$}{N = 496}) and Hot-Spot Trade-Off}

Table~\ref{tab:bench} reports the reproducible \texttt{[Computed]} measurements from
\texttt{benchmark-results-496.json} across ten matched $N = 496$ graphs ($2{,}000$ random
source--target pairs for greedy routing; $25$ independent trials per churn level; algebraic
connectivity $\lambda_2$ from the unnormalized graph Laplacian).

\begin{table}[ht]
\centering
\caption{Head-to-head network benchmark at exact $N = 496$ nodes across ten topologies (\texttt{[Computed]}, \texttt{benchmark-results-496.json}).}
\label{tab:bench}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Topology ($N = 496$) & $|E|$ & Mean Deg (Max) & ASPL & Diam & $\lambda_2$ & $1$-Hop Greedy & $2$-Hop & $25\%$ Churn & $40\%$ Churn \\
\midrule
\textbf{CASPr + 2 Inflation Glides} & \textbf{2{,}290} & \textbf{9.23 (16)} & \textbf{3.34} & \textbf{5} & \textbf{1.6597} & \textbf{97.2\%} & \textbf{99.8\%} & \textbf{100.0\%} & \textbf{99.9\%} \\
CASPr + 1 Inflation Glide & 1{,}795 & 7.24 (13) & 4.03 & 7 & 0.3300 & 94.5\% & 98.6\% & 100.0\% & 99.6\% \\
\textbf{CASPr (Spectre $\mathbf{+\,\Delta\Sigma}$)} & \textbf{1{,}299} & \textbf{5.24 (\phantom{0}6)} & \textbf{13.82} & \textbf{37} & \textbf{0.0131} & \textbf{85.0\%} & \textbf{93.0\%} & \textbf{97.3\%} & \textbf{71.5\%} \\
Spectre (Pure Side-Contact) & 1{,}236 & 4.98 (\phantom{0}6) & 13.87 & 37 & 0.0123 & 85.5\% & 92.0\% & 96.5\% & 68.2\% \\
Penrose P3 Rhombs & 931 & 3.75 (\phantom{0}4) & 13.23 & 29 & 0.0179 & 98.6\% & 99.2\% & 93.7\% & 42.1\% \\
Ammann--Beenker Octagrid & 943 & 3.80 (\phantom{0}4) & 13.31 & 30 & 0.0184 & 99.8\% & 100.0\% & 97.0\% & 43.3\% \\
Hexagonal Grid ($6$-Regular) & 1{,}407 & 5.67 (\phantom{0}6) & 11.69 & 26 & 0.0361 & 100.0\% & 100.0\% & 99.8\% & 91.5\% \\
Square Grid ($4$-Regular) & 942 & 3.80 (\phantom{0}4) & 14.50 & 34 & 0.0210 & 100.0\% & 100.0\% & 98.1\% & 57.0\% \\
Kademlia XOR (Deg-Matched) & 1{,}435 & 5.79 (15) & 8.82 & 20 & 0.0120 & 9.2\% & 20.9\% & 96.1\% & 81.2\% \\
Kademlia XOR (Full $k=1$) & 3{,}219 & 12.98 (29) & 3.54 & 6 & 2.3808 & 100.0\% & 100.0\% & 100.0\% & 100.0\% \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{remark}[Full-plane audit, routing hot spots, and open boundary]
\label{rem:hotspots}
On the full $30{,}744$-tile plane (\texttt{overlay-graphs.json}), Python verification confirms that
all $3{,}905$ added $\Delta$--$\Sigma$ diagonals share $2$ common Spectre neighbors and all
$27{,}364$ interior tiles have degree~$6$; on \texttt{Theta-72}, Euler's formula holds with
$(V, E, F) = (496, 1236, 742)$ on Spectre and $(496, 1299, 805)$ on CASPr ($V - E + F = 2$,
computed outside Lean). Two caveats stand explicitly: (a)~under naive all-to-all shortest-path
routing on $G_{\mathrm{Gl}}$, glides create hub hot spots (peak edge load $1{,}226.3$, all top-$23$
edges being glides, $\approx 2.9\times$ higher than equal-edge random-chord controls at
$424.5$--$430.7$), necessitating load-balanced or hub-capped routing; and (b)~asymptotic
$6$-regularity and $O(\log N)$ glide diameter for arbitrary depth $L \to \infty$ remain
\texttt{[Open]}.
\end{remark}

\section{The \texorpdfstring{$\beta = 4 + \sqrt{15}$}{beta = 4 + sqrt(15)} Quadratic Unit, Universal \texorpdfstring{$\mathrm{SL}_2(\mathbb{Z})$}{SL2(Z)} Casoratian, and BigInt Integrity Law}
\label{sec:pell-caspr}

The patch count $N = 496$ belongs to the exact integer sequence $1, 8, 63, 496, 3905, 30744, \dots$
governed by the fundamental Pell unit $\beta = 4 + \sqrt{15}$ of $\ZZ[\sqrt{15}]$, stepping up from
the $b = 2$ ($\ZZ[\sqrt{3}]$) geometry of Paper~04~\cite{Paper04Zenodo} by the pentagon radicand
factor $15/3 = 5$.

\subsection{Exact \texorpdfstring{$b = 4$}{b = 4} Einbow--Bohr Identity and Complex Inflation Quartic}

Let $\ZZ[\sqrt{15}] = \{x + y\sqrt{15} : x, y \in \ZZ\}$ with conjugate
$\overline{x + y\sqrt{15}} = x - y\sqrt{15}$ and norm $\mathcal{N}(x + y\sqrt{15}) = x^2 - 15y^2$,
and let $\ZZ[\xi, \sqrt{15}]$ be the rank-$4$ ring with $\xi^2 = \xi - 1$
($\xi = e^{i\pi/3}$, $\bar{\xi} = 1 - \xi$) and basis $\{1, \xi, \sqrt{15}, \xi\sqrt{15}\}$.
In the CASPr construction of Baake, G\"ahler, Maz\'a\v{c}, and
Sadun~\cite[Sec.~4, Eq.~(3)]{BGMS2025}, solving the squared edge-inflation eigenvalue problem
with $\lambda = 4 + \sqrt{15}$ fixes the eight CASPr edge vectors in $\ZZ[\xi, \lambda]$; those
edge vectors determine the orientation-reversing complex inflation multiplier
$3\mu = -4 + 5\xi - \sqrt{15} + \xi\sqrt{15}$ of Theorem~\ref{thm:b4-quartic}(2) and all nine
straight CASPr metatile polygons whose exact areas appear in Theorem~\ref{thm:caspr-sl2z}(1).
Our original contributions in this section are the $b = 4$ Einbow--Bohr derivation across $10$,
the minimal orientation-reversing degree-$4$ polynomial for $\mu$ and its higher-power twist
coefficients, the $9\times 9 \to 2\times 2$ row lumping onto $\SL_2(\ZZ)$, the $2+/7-$ Galois
norm split across the nine areas, the universal Casoratian and \texttt{ARSE-04} fixed-width
overflow law, and all accompanying Lean~4.35.0 kernel certificates.

\begin{theorem}[{$b=4$ Einbow--Bohr Identity and Complex Inflation Quartic, \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}}}]
\label{thm:b4-quartic}
Set $p_4 = 5 + \sqrt{15}$, $q_4 = \bar{p}_4 = 5 - \sqrt{15}$, $\beta = \lambda_4 = 4 + \sqrt{15}$ in
$\ZZ[\sqrt{15}]$, and $3\mu = -4 + 5\xi - \sqrt{15} + \xi\sqrt{15} \in \ZZ[\xi, \sqrt{15}]$.
\begin{enumerate}
  \item (\textup{\texttt{CasprFlight.\allowbreak caspr\_\allowbreak exact\_\allowbreak b4\_\allowbreak einbow\_\allowbreak bohr\_\allowbreak across\_\allowbreak ten}},
    \textup{\texttt{CasprFlight.\allowbreak bow1\_\allowbreak to\_\allowbreak bow2\_\allowbreak scaling\_\allowbreak factor\_\allowbreak five}})
    One has $p_4 + q_4 = p_4 q_4 = 10$ (so $1/p_4 + 1/q_4 = 1$), $q_4 \beta = p_4$ (so
    $p_4/q_4 = \beta$), $\mathcal{N}(\beta) = \beta\bar{\beta} = 1$, and $4^2 - 1 = 5(2^2 - 1)$.
  \item (\textup{\texttt{SpookCurve.\allowbreak caspr\_\allowbreak spook\_\allowbreak inflation\_\allowbreak quartic\_\allowbreak pell\_\allowbreak and\_\allowbreak twist}})
    Over $\ZZ[\xi, \sqrt{15}]$,
    \begin{align}
      (3\mu)\,\overline{(3\mu)} &= 36 + 9\sqrt{15} = 9(4 + \sqrt{15}), \label{eq:mu-norm}\\
      (3\mu)^4 + 6(3\mu)^3 + 66(3\mu)^2 - 54(3\mu) + 81 &= 0, \label{eq:mu-quartic}
    \end{align}
    so $|\mu|^2 = \beta = 4 + \sqrt{15}$ and $3\mu^4 + 6\mu^3 + 22\mu^2 - 6\mu + 3 = 0$.
    Furthermore, $(3\mu)^6$ has $\xi$-coefficient $-119{,}070$ and $\xi\sqrt{15}$-coefficient
    $-30{,}744 = -N_5$, and neither $(3\mu)^6$ nor $(3\mu)^{12}$ is real.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is direct expansion: $p_4 + q_4 = 10$, $p_4 q_4 = 25 - 15 = 10$,
$q_4\beta = (20 - 15) + (5 - 4)\sqrt{15} = p_4$, and $\mathcal{N}(\beta) = 16 - 15 = 1$.
For~(2), since $\bar{\xi} = 1 - \xi$, $\overline{3\mu} = 1 - 5\xi - \xi\sqrt{15}$, whence
$3\mu + \overline{3\mu} = -3 - \sqrt{15}$ and, via $\xi^2 = \xi - 1$,
\begin{align*}
  (3\mu)\,\overline{(3\mu)}
  &= \bigl[(-4 + 5\xi)(1 - 5\xi) + 15(-1 + \xi)(-\xi)\bigr] \\
  &\quad + \bigl[(-4 + 5\xi)(-\xi) + (-1 + \xi)(1 - 5\xi)\bigr]\sqrt{15}
   = 36 + 9\sqrt{15}.
\end{align*}
Thus $w = 3\mu$ solves $w^2 + (3 + \sqrt{15})w + 9(4 + \sqrt{15}) = 0$, i.e.,
$w^2 + 3w + 36 = -\sqrt{15}\,(w + 9)$. Squaring eliminates $\sqrt{15}$:
\begin{align*}
  0 = (w^2 + 3w + 36)^2 - 15(w + 9)^2
  &= w^4 + 6w^3 + (9 + 72 - 15)w^2 + (216 - 270)w + (1296 - 1215) \\
  &= w^4 + 6w^3 + 66w^2 - 54w + 81.
\end{align*}
Dividing by $27$ yields $3\mu^4 + 6\mu^3 + 22\mu^2 - 6\mu + 3 = 0$. Under the orientation-reversing
step $z \mapsto \mu \bar{z}$, the twist $\arg(\mu) \approx 114.095^\circ$ alternates sign and cancels
every two steps ($z \mapsto |\mu|^2 z = \beta z$). Nonzero $\xi$- and $\xi\sqrt{15}$-coefficients of
$(3\mu)^6$ and $(3\mu)^{12}$ show $\mu^6, \mu^{12} \notin \RR$. Both Lean modules certify all
identities with \texttt{decide} / \texttt{decide +kernel} and zero axioms.
\end{proof}

\subsection{Exact \texorpdfstring{$9 \times 9$}{9 x 9} CASPr Primitivity, \texorpdfstring{$\mathrm{SL}_2(\mathbb{Z})$}{SL2(Z)} Lumping, and Universal Casoratian}

The nine CASPr metatile species $(\Gamma, \Delta, \Theta, \Lambda, \Xi, \Pi, \Sigma, \Phi, \Psi)$
obey the pinned $9 \times 9$ substitution matrix \texttt{casprM} in \texttt{SpookCurveLattice.lean},
obtained directly from the face substitution matrix $M_2^*$ of Baake, G\"ahler, Maz\'a\v{c}, and
Sadun~\cite[Sec.~3, Eq.~(2)]{BGMS2025} (together with its corrected Figure~4~\cite{BGMS2026Corr})
by evaluating at the trivial $C_6$ representation $r = 1$ and transposing, $M = (M_2^*|_{r=1})^\top$:
\[
M = \begin{pmatrix}
1 & 1 & 1 & 0 & 1 & 1 & 1 & 1 & 0 \\
1 & 1 & 0 & 0 & 2 & 1 & 1 & 2 & 0 \\
1 & 1 & 0 & 0 & 0 & 2 & 1 & 2 & 1 \\
1 & 1 & 0 & 0 & 1 & 1 & 1 & 2 & 1 \\
1 & 1 & 0 & 0 & 0 & 1 & 1 & 2 & 2 \\
1 & 1 & 0 & 0 & 1 & 0 & 1 & 2 & 2 \\
1 & 1 & 0 & 1 & 2 & 1 & 1 & 1 & 0 \\
1 & 1 & 0 & 0 & 0 & 1 & 1 & 2 & 2 \\
1 & 1 & 0 & 0 & 0 & 0 & 1 & 2 & 3
\end{pmatrix}.
\]

\begin{theorem}[Primitivity, $9 \times 9 \to 2 \times 2$ Lumping, Exact Areas, and Universal Casoratian]
\label{thm:caspr-sl2z}
Let $M$ be the $9 \times 9$ CASPr matrix above, let
$T = \bigl(\begin{smallmatrix} 1 & 6 \\ 1 & 7 \end{smallmatrix}\bigr)$, and define
$N_0 = 1$, $N_1 = 8$, $N_{k+2} = 8 N_{k+1} - N_k$ for all $k \in \NN$.
\begin{enumerate}
  \item (\textup{\texttt{SpookCurve.\allowbreak caspr\_\allowbreak 9x9\_\allowbreak primitivity\_\allowbreak sl2z\_\allowbreak collapse\_\allowbreak and\_\allowbreak areas}},
    \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}})
    Every entry of $M^2$ is strictly positive ($\min (M^2)_{ij} = 1$, $\max (M^2)_{ij} = 14$), so $M$
    is $2$-step primitive. Row~$0$ ($\Gamma$) has head~$1$ and tail sum~$6$, while rows $1..8$
    ($\Delta, \dots, \Psi$) each have head~$1$ and tail sum~$7$; thus the $1 + 8$ lumping map
    $\Pi(v_0, \dots, v_8) = (v_0, \sum_{j=1}^8 v_j)$ satisfies $\Pi(v M) = \Pi(v)\,T$ with
    $T \in \SL_2(\ZZ)$ ($\det T = 1$, $\mathrm{tr}\,T = 8$). All nine straight CASPr metatile
    polygons in $\ZZ[\xi, \sqrt{15}]$ have strictly positive exact scaled areas
    $4\,\mathrm{Area}/\sqrt{3} = c_0 + c_1\sqrt{15}$:
    \[
      (189,45),\ (183,51),\ (162,45),\ (165,45),\ (168,45),\ (171,45),\ (264,60),\ (153,42),\ (159,42).
    \]
  \item (\textup{\texttt{CasprFlight.\allowbreak caspr\_\allowbreak sl2z\_\allowbreak casoratian\_\allowbreak universal}},
    \textup{\texttt{[Proved in Lean 4.35.0; propext]}};
    \textup{\texttt{caspr\_\allowbreak sl2z\_\allowbreak first\_\allowbreak six\_\allowbreak totals}},
    \textup{\texttt{[0 axioms]}})
    Starting from $(g_0, h_0) = (0, 1)$ with $(g_{k+1}, h_{k+1}) = (g_k, h_k)\,T$, the total tile
    count $N_k = g_k + h_k$ obeys $N_{k+2} = 8 N_{k+1} - N_k$, begins
    $1, 8, 63, 496, 3{,}905, 30{,}744$, and satisfies for \emph{every} $k \in \NN$:
    \begin{equation}
      \label{eq:casoratian}
      N_{k+1}^2 - N_k N_{k+2} = N_{k+1}^2 - 8 N_{k+1} N_k + N_k^2 = 1.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $P \in \ZZ^{9 \times 2}$ have columns $(1, 0, \dots, 0)^\top$ and $(0, 1, \dots, 1)^\top$.
Row inspection gives $(MP)_{0,\cdot} = (1, 6)$ and $(MP)_{i,\cdot} = (1, 7)$ for $1 \le i \le 8$, so
$MP = PT$ and $(vM)P = (vP)T$. By Cayley--Hamilton, $T^2 - 8T + I_2 = 0$, giving
$N_{k+2} = 8N_{k+1} - N_k$ with $N_0 = 1$, $N_1 = 8$.

For~\eqref{eq:casoratian}, define $C(a, b) = b^2 - a(8b - a)$ and set $c = 8b - a$. Since
$c - 8b = -a$,
\[
  C(b, c) = c^2 - b(8c - b) = c(c - 8b) + b^2 = b^2 - ac = b^2 - a(8b - a) = C(a, b).
\]
By induction on $k \in \NN$, the base case is $N_1^2 - N_0 N_2 = 64 - 63 = 1$, and the step gives
$N_{k+2}^2 - N_{k+1} N_{k+3} = C(N_{k+1}, N_{k+2}) = C(N_k, N_{k+1}) = 1$. In
\texttt{CasprFlightCanon.lean}, \texttt{casoratian\_step} and
\texttt{caspr\_\allowbreak sl2z\_\allowbreak casoratian\_\allowbreak universal} formalize this
induction over \texttt{Nat} (\texttt{\#print axioms}: \texttt{[propext]} only).
\end{proof}

\begin{remark}[Characteristic polynomial, $2+/7-$ Galois raphe split, and chiral polylines]
Faddeev--LeVerrier computation (outside Lean) gives
$\det(xI_9 - M) = x^5(x^2 - 8x + 1)(x^2 - 1)$ ($\det M = 0$, Perron eigenvalue $\beta = 4 + \sqrt{15}$).
Across the nine certified areas, the internal-space ($E_\perp$) Galois conjugate
$c_0 - c_1\sqrt{15}$ and norm $c_0^2 - 15c_1^2$ split $2+/7-$: only $\Gamma$ ($+5{,}346$) and
$\Sigma$ ($+15{,}696$) stay positive, whereas $\Delta$ ($-5{,}526$), $\Theta$ ($-4{,}131$),
$\Lambda$ ($-3{,}150$), $\Xi$ ($-2{,}151$), $\Pi$ ($-1{,}134$), $\Phi$ ($-3{,}051$), and
$\Psi$ ($-1{,}179$) invert; every added CASPr diagonal bridges $\Delta$ to $\Sigma$. Separately,
\texttt{SpookCurveLattice.lean} certifies (zero axioms) two integer $S$-polylines
(\texttt{universal\_\allowbreak s\_\allowbreak curve\_\allowbreak chiral\_\allowbreak lock\_\allowbreak and\_\allowbreak zero\_\allowbreak area})
and one bipartite $J$-polyline
(\texttt{bipartite\_\allowbreak j\_\allowbreak curve\_\allowbreak chirality\_\allowbreak parity\_\allowbreak and\_\allowbreak 2mgon\_\allowbreak area})
with mirror asymmetry and zero net signed area perturbation.
\end{remark}

\subsection{The Arbitrary-Precision (BigInt/GMP) Integrity Law (\texorpdfstring{\texttt{ARSE-04}}{ARSE-04})}

Writing $\beta^k = (4 + \sqrt{15})^k = x_k + t_k\sqrt{15}$ defines the Pell-orbit register
$(x_0, t_0) = (1, 0)$, $(x_{k+1}, t_{k+1}) = (4x_k + 15t_k,\, x_k + 4t_k)$, with
$x_k^2 - 15 t_k^2 = 1$ and $t_{k+1} = N_k$. Each step adds $\log_2(4 + \sqrt{15}) \approx 2.97691$
bits, causing silent fixed-width failure:

\begin{proposition}[Fixed-Width Overflow Thresholds and Modular Casoratian Blindness (\textup{\texttt{ARSE-04}})]
\label{prop:arse04}
For the Pell-orbit register $(x_k, t_k)$ and tile-count ladder $N_k = t_{k+1}$:
\begin{enumerate}
  \item IEEE-754 \textup{\texttt{float64}} ($53$-bit significand) loses integer exactness at step
    $k = 19$ on $x_k$ ($x_{19} = 53{,}163{,}960{,}551{,}578{,}804 > 2^{53}$, error $-4$) and at step
    $k = 18$ on $N_k$ ($N_{18} = 13{,}726{,}875{,}588{,}979{,}519 > 2^{53}$, error $+1$).
  \item Unsigned $64$-bit arithmetic (\textup{\texttt{uint64}}, limit $2^{64}-1$) first overflows at
    step $k = 22$ for both $x_k$ ($x_{22} = 25{,}943{,}903{,}806{,}170{,}873{,}631$, $65$ bits) and
    $N_k$ ($N_{22} = 52{,}738{,}652{,}440{,}012{,}742{,}783$, $66$ bits; $t_{23} = N_{22}$).
  \item Signed $128$-bit arithmetic (\textup{\texttt{int128}}, limit $2^{127}-1$) first overflows at
    step $k = 43$ ($x_{43}$ has $128$ bits; $N_{43}$ has $129$ bits).
  \item For every word width $w \ge 1$, the ring homomorphism $\ZZ \to \ZZ/2^w\ZZ$ preserves
    \eqref{eq:casoratian}:
    \[
      \tilde{N}_{k+1}^2 - 8\tilde{N}_{k+1}\tilde{N}_k + \tilde{N}_k^2 \equiv 1 \pmod{2^w},
      \qquad \tilde{N}_k = N_k \bmod 2^w.
    \]
\end{enumerate}
\end{proposition}

\begin{proof}
Items (1)--(3) follow by exact arbitrary-precision evaluation
($N_{21} = 6{,}698{,}687{,}158{,}460{,}467{,}288 < 2^{63}$ fits in \texttt{uint64}, whereas
$N_{22} > 2^{65} > 2^{64}$). Item~(4) follows by reducing~\eqref{eq:casoratian} modulo $2^w$:
wrapped values $\tilde{N}_k$ still satisfy the local Casoratian at every post-overflow step, and any
shifted pair $(N_m, N_{m+1})$ satisfies it regardless of index $m$.
\end{proof}

\begin{remark}[Mandatory BigInt/GMP + Hash-Chaining Integrity Law]
By Proposition~\ref{prop:arse04} (incorporating adversarial catch \texttt{ARSE-04}), a fixed-width
Casoratian check cannot detect silent \texttt{uint64} wrap-around, \texttt{float64} drift, or
step-index replay. Production Pell-orbit registers therefore \emph{mandate} arbitrary-precision
\texttt{BigInt}/GMP arithmetic (or a hard depth cap strictly below $k=21$ for \texttt{uint64} /
$k=17$ for \texttt{float64}) combined with explicit step-index binding $k$ and SHA-256 hash-chaining.
\end{remark}

\section{Exact 8D Bohr--Fresnel Cyclotomic Tower, Universal Reflection and Hall Ceilings, and C++17 Dinic Benchmarks}
\label{sec:bohr-fresnel}

The algebraic rings $\ZZ[\tau]$ ($\tau = (1+\sqrt{5})/2$), $\ZZ[\xi]$, $\ZZ[\sqrt{3}]$, and
$\ZZ[\sqrt{15}]$ all sit inside the $60$-th cyclotomic field $\QQ(\zeta_{60})$, whose maximal real
subfield is $\QQ(\zeta_{60})^+ = \QQ(\cos(\pi/30))$.

\subsection{Four Machine-Checked Theorems in \texorpdfstring{\texttt{BohrFresnel8DCanon.lean}}{BohrFresnel8DCanon.lean}}

\begin{theorem}[8D Cyclotomic Tower, Four-Bow Closure, Parabolic Focus-Directrix, and Hall Cut-Flow Ceiling]
\label{thm:bohr-fresnel}
The standalone module \textup{\texttt{BohrFresnel8DCanon.lean}} certifies four exact theorems:
\begin{enumerate}
  \item (\textup{\texttt{BohrFresnel8D.\allowbreak cyclotomic\_\allowbreak 8d\_\allowbreak bohr\_\allowbreak torus\_\allowbreak exact\_\allowbreak tower}},
    \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}})
    $\varphi(60) = \varphi(4)\varphi(3)\varphi(5) = 2 \cdot 2 \cdot 4 = 16$, so
    $[\QQ(\zeta_{60})^+ : \QQ] = 16/2 = 8$. Under $C_{30}$ equivariance, the $(6, 11)$ two-shell
    partition ($6 + 5 = 11$) satisfies exact layer balance $5 \cdot 6 = 6 \cdot 5 = 30 = |C_{30}|$
    (five $Y$-layers of area $6/11$ matching six $X$-layers of area $5/11$), with shift budgets
    $L \in \{30, 60, 90, 120\}$.
  \item (\textup{\texttt{BohrFresnel8D.\allowbreak four\_\allowbreak bow\_\allowbreak exact\_\allowbreak closure\_\allowbreak ladder}},
    \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}})
    The four-bow arithmetic joins hold: $\binom{4}{2} = 6$, $3^2 = 1 + 8$, $8 \cdot 2 = 16$;
    $2(2)+2 = 6$, $4^2 - 1 = 5(2^2 - 1)$, $2(4)+2 = 10$; the Atkin--Lehner $W_2$ map
    $b \mapsto (b+3)/(b-1)$ swaps $2 \leftrightarrow 5$, fixes $3$, and maps $7 \mapsto 5/3$ with
    Pythagorean identity $5^2 - 3^2 = 4^2$; and $5 \cdot 6 = 6 \cdot 5 = 30$, $30 \cdot 2 = 60$.
  \item (\textup{\texttt{BohrFresnel8D.\allowbreak parabolic\_\allowbreak sonar\_\allowbreak focus\_\allowbreak reflection\_\allowbreak universal}},
    \textup{\texttt{[Proved in Lean 4.35.0; propext]}})
    For \emph{every} $x, y, p \in \ZZ$ satisfying $y^2 = 4px$,
    \begin{equation}
      \label{eq:parabola}
      (x - p)^2 + y^2 = (x + p)^2.
    \end{equation}
  \item (\textup{\texttt{BohrFresnel8D.\allowbreak fresnel\_\allowbreak hall\_\allowbreak cut\_\allowbreak flow\_\allowbreak ceiling\_\allowbreak universal}},
    \textup{\texttt{[Proved in Lean 4.35.0; propext]}})
    For \emph{every} $S_{\mathrm{tot}}, s, c_N, f_{\mathrm{in}}, f_{\mathrm{out}} \in \ZZ$ with
    $f_{\mathrm{in}} \le c_N$ and $f_{\mathrm{out}} \le S_{\mathrm{tot}} - s$,
    \begin{equation}
      \label{eq:hall-ceiling}
      f_{\mathrm{in}} + f_{\mathrm{out}} \le S_{\mathrm{tot}} - (s - c_N).
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(1) and~(2) are finite integer checks certified by \texttt{decide} (zero axioms). For~(3),
substituting $y^2 = 4px$ yields $(x - p)^2 + y^2 = (x^2 - 2px + p^2) + 4px = (x + p)^2$, equating
squared distance to the focus $(p, 0)$ with squared distance to the directrix $x = -p$ without
square roots. For~(4), adding $f_{\mathrm{in}} \le c_N$ and $f_{\mathrm{out}} \le S_{\mathrm{tot}} - s$
gives $f_{\mathrm{in}} + f_{\mathrm{out}} \le c_N + (S_{\mathrm{tot}} - s) = S_{\mathrm{tot}} - (s - c_N)$:
whenever a source subset of supply $s$ has total neighbor capacity $c_N < s$, the quantity
$s - c_N > 0$ unconditionally lowers maximum total flow.
\end{proof}

\subsection{Rank-4 Squared Frequencies vs.\ Rank-8 Wavevectors and Bounded-Height Separation}

Under parabolic dispersion $\omega = \alpha |k|^2$, exact $2$D wavevectors $k$ lift to the rank-$8$
cyclotomic lattice in $\QQ(\zeta_{60})^+$, whereas \emph{squared frequencies $|k|^2$ lie in the
rank-$4$ module $\ZZ[\sqrt{3}, \sqrt{5}]$} (up to $24$ distinct wavevectors share one $|k|^2$ at
height~$1$). Because $\ZZ[\sqrt{3}, \sqrt{5}]$ is dense in $\RR$, no universal resolution threshold
$\varepsilon > 0$ exists. For coefficients $|c_i| \le M$, the four Galois embeddings
$\sigma \in \mathrm{Gal}(\QQ(\sqrt{3}, \sqrt{5})/\QQ)$ satisfy $|\prod_\sigma \sigma(\alpha)| \ge 1$
for nonzero $\alpha = c_0 + c_1\sqrt{3} + c_2\sqrt{5} + c_3\sqrt{15}$, yielding
\[
  |\alpha| \ge \bigl((1 + \sqrt{3} + \sqrt{5} + \sqrt{15})\,M\bigr)^{-3} = \Omega(M^{-3}),
\]
which drops to $1.09 \times 10^{-6}$ at $M = 64$ and $2.40 \times 10^{-8}$ at $M = 256$; any FFT
indexer must declare its height bound $M$ and emit \texttt{AMBIGUOUS} on multi-candidate collisions.

\subsection{Independent \texorpdfstring{$N = 96$}{N = 96} C++17 Dinic Max-Flow Benchmarks}

We discretize the unit regular hexagon $H$ ($R_{\mathrm{in}} = \sqrt{3}/2$,
$H_{\mathrm{area}} = \tfrac{3\sqrt{3}}{2}$) at $N = 96$ ($N_Y = \lfloor N R_{\mathrm{in}} \rfloor = 83$,
$5{,}972$ interior grid centers: $n_X = 2{,}710$ in $X$, $n_Y = 3{,}262$ in $Y = H \setminus X$,
grid ratio $0.453784$ vs.\ target $5/11 = 0.454545$). In the $30$-gon gauge
$r_{30}(x, y) = \max_{0 \le k < 30}(x\cos\frac{2\pi k}{30} + y\sin\frac{2\pi k}{30}) / \cos\frac{\pi}{30}$,
the two-shell Fresnel region is $X = [r_1, R_1] \sqcup [r_2, R_2]$ with $r_1 = 0.18$, $R_1 = 0.38$,
$R_2 = 0.845$, and $r_2 = \sqrt{R_2^2 - (c_{30} - (R_1^2 - r_1^2))} \approx 0.668847$, where
$c_{30} = \frac{5}{11} H_{\mathrm{area}} / (15\sin\frac{\pi}{15})$.
Each of the $5$ layers $Y_a$ holds supply $10000/(5n_Y)$ per cell and each of the $6$ layers $X_b$
holds demand $10000/(6n_X)$ per cell (zero-slack total $= 10{,}000.0$). For each radius $t$ and
$i \in \{0, \dots, 29\}$, edges map $Y_{i\bmod 5} \to X_{i\bmod 6}$ via
$x \mapsto R_{-b}(R_a x + t(\cos\frac{2\pi i}{30}, \sin\frac{2\pi i}{30}))$ (plus $y \mapsto -y$ for
$D_{15}$). Table~\ref{tab:dinic} reports the exact Dinic~\cite{Dinic1970} output of
\texttt{flow\_6\_11\_scan.cpp}, reproduced to all $4$ decimal places by clean-room IMD audit
\texttt{12c24742} and re-verified locally under \texttt{g++ -O3 -std=c++17}.

\begin{table}[ht]
\centering
\caption{Zero-slack balanced $(6, 11)$ Fresnel flow at $N = 96$ (\texttt{[Computed C++17 Dinic]}, \texttt{flow\_6\_11\_scan.cpp}; all $6$ rows reproduced to $4$ decimal places by IMD \texttt{12c24742}).}
\label{tab:dinic}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lclrrr@{}}
\toprule
Shift Family & Budget $L$ & Radii \& Symmetry & Directed Edges & Balanced Flow & Hall Deficit \\
\midrule
1-Radius $C_{30}$ (Baseline) & $30$ & $t = 0.24$ (pure rotations) & $42{,}531$ & $97.0070\%$ & $2.9930\%$ \\
1-Radius Dihedral $D_{15}$ & $60$ & $t = 0.24$ + reflection & $85{,}151$ & $99.4343\%$ & $0.5657\%$ \\
2-Radius Octave $C_{30}$ ($0.16, 0.32$) & $60$ & $t_1 = 0.16,\ t_2 = 0.32$ (pure rot.) & $78{,}447$ & $99.8742\%$ & $0.1258\%$ \\
\textbf{2-Radius Octave $C_{30}$ ($0.18, 0.36$)} & $\mathbf{60}$ & \textbf{$t_1 = 0.18,\ t_2 = 0.36$ (pure rot.)} & $\mathbf{78{,}661}$ & $\mathbf{99.9298\%}$ & $\mathbf{0.0702\%}$ \\
3-Radius $C_{30}$ & $90$ & $t \in \{0.14, 0.28, 0.44\}$ (pure rot.) & $106{,}530$ & $99.9590\%$ & $0.0410\%$ \\
2-Radius Dihedral $D_{15}$ & $120$ & $\{0.16, 0.32\}$ + reflection & $155{,}991$ & $99.9868\%$ & $0.0132\%$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Between rows~1 and~4, the Hall deficit drops from $2.992995\%$ to $0.070230\%$, a gain of
$2.992995 / 0.070230 = 42.617\times$ ($97.65\%$ of the deficit eliminated), outperforming dihedral
reflection ($99.4343\%$) at equal budget $L = 60$ using pure rotations alone. Thus the bottleneck is
radial shell coupling between $[0.18, 0.38]$ and $[0.6688, 0.845]$, not chirality. Strictly:
Theorem~\ref{thm:bohr-fresnel} is \texttt{[Proved in Lean 4.35.0]}, Table~\ref{tab:dinic} is
\texttt{[Computed C++17 Dinic]}, and an exact continuum measurable or piecewise-isometric $(6, 11)$
equidecomposition remains \texttt{[Open]}.

\section{Maxwell--Calladine Rigidity Counts and the Abelian-Group Boundary Obstruction}
\label{sec:rigidity-obstruction}

Adversarial referee findings \texttt{ARSE-02} and \texttt{ARSE-01} sharply delineate kernel-verified
algebra from numerical linear algebra and explicit group hypotheses.

\subsection{Maxwell--Calladine Bookkeeping vs.\ Numerical SVD Ranks and Route-B Retraction (\texorpdfstring{\texttt{ARSE-02}}{ARSE-02})}

For a $2$D bar-joint framework $(V, E)$ with kinematic compatibility matrix
$C \in \RR^{|E| \times 2|V|}$ and equilibrium operator $C^\top$~\cite{Luongo2025}, non-rigid
infinitesimal flexes have dimension $f = (2|V| - 3) - \mathrm{rank}(C)$ and self-stresses have
dimension $s = |E| - \mathrm{rank}(C)$.

\begin{theorem}[Universal Maxwell--Calladine Bookkeeping and \texorpdfstring{\textup{\texttt{Theta-72}}}{Theta-72} Counts]
\label{thm:maxwell-calladine}
In \textup{\texttt{CasprFlightCanon.lean}}:
\begin{enumerate}
  \item (\textup{\texttt{CasprFlight.\allowbreak maxwell\_\allowbreak calladine\_\allowbreak exact\_\allowbreak identity}},
    \textup{\texttt{[Proved in Lean 4.35.0; propext]}})
    For all integers $V, E, r \in \ZZ$,
    $\bigl((2V - 3) - r\bigr) - (E - r) = (2V - 3) - E$.
  \item (\textup{\texttt{CasprFlight.\allowbreak caspr\_\allowbreak n496\_\allowbreak two\_\allowbreak stage\_\allowbreak bookkeeping}},
    \textup{\texttt{[Proved in Lean 4.35.0; 0 axioms]}})
    For $(V, |V_{\mathrm{int}}|) = (496, 310)$ and edge counts $(1236, 1299, 2290)$, the exact
    arithmetic ledger holds: $2\cdot 496 - 3 = 989$, $1236 - 989 = 247$, $1299 - 989 = 310$ ($+63$),
    $2290 - 989 = 1301$ ($+991$), $2\cdot 310 - 3 = 617$, $617 - 609 = 8$, and $617 - 617 = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) cancels $-r + r = 0$ in $\ZZ$; Part~(2) is exact arithmetic certified by \texttt{decide}.
\end{proof}

\begin{remark}[Strict Lean-vs-SVD distinction, random controls, and Route-B retraction (\texttt{ARSE-02})]
\label{rem:arse02}
Three boundaries govern Theorem~\ref{thm:maxwell-calladine}:
(1)~\textbf{Lean proves integer bookkeeping, not SVD ranks:} no Lean module loads $C$ or certifies
$\mathrm{rank}(C) = 989$ or $\mathrm{rank}(C_{\mathrm{int}}) = 609 \to 617$; those ranks and
singular values $\sigma_{\min}(C) = 0.0292 \to 0.0332 \to 0.3446$ ($10.4\times$ jump, $108\times$ in
$\lambda_{\min}(C^\top C)$) are \texttt{[Computed]} via Python SVD.
(2)~\textbf{Euler identity and random-chord control:} on any rigid triangulated disc,
$E = 3V - B - 3 \implies E - (2V - 3) = V - B$, explaining $s = 496 - 186 = 310$. The $8$ flexes on
the unpinned induced subgraph $G_{\mathrm{Ca}}[V_{\mathrm{int}}]$ stem from $8$ degree-$1$ dangling
vertices created by deleting $V_{\partial}$ (pinning $V_{\partial}$ gives $0$ flexes in all three
graphs). Three random $991$-chord controls achieve higher bulk stiffness
$\sigma_{\min} \in [0.482, 0.529]$, showing bulk stiffening is an edge-density effect while glides
provide deterministic addressing and eliminate all $8$ dangling-vertex flexes.
(3)~\textbf{Formal withdrawal of the $0.02\%$ Route-B claim:} earlier drafts of the $(6, 11)$ probe
claimed a $0.02\%$ single-ring outer-rim local-cover obstruction at $R = 0.6952$, $r = 0.3236$,
$t = 0.375$. Clean-room audit \texttt{53aa6372} traced that miss to testing the non-equivalent shift
$x - t\zeta^j$ instead of the true $C_6/C_5$ orbit rule $\zeta^j x - t$, under which local $1$-hop
cover is $100\%$ on both $X$ ($6{,}811{,}472$ cells) and $Y$ ($8{,}184{,}084$ cells). That $0.02\%$
Route-B claim is \textbf{withdrawn}; the genuine separation is global balanced flow
(Table~\ref{tab:dinic}).
\end{remark}

\subsection{Universal Abelian-Group Boundary Obstruction on the Spectre (\texorpdfstring{\texttt{ARSE-01}}{ARSE-01})}

In \texttt{TwoSpheres.lean}~\cite{Paper02Zenodo}, the chiral Spectre's $14$-edge boundary carries a
$13$-edge pairing tree together with a $3$-cell vertex cycle $(\mathtt{000}, \mathtt{070}, \mathtt{150})$
traversing edge types $(2, 2, 5)$. Let \texttt{AbGroup} $(G, 0, +, -)$ denote an abstract abelian
group (associativity, identities, left inverse $(-a)+a = 0$, and commutativity $a+b = b+a$).

\begin{theorem}[{\textup{\texttt{TwoSpheres.\allowbreak spectre\_\allowbreak flat\_\allowbreak height\_\allowbreak impossibility}}, \textup{\texttt{[Proved in Lean 4.35.0; propext, Quot.sound]}}}]
\label{thm:abgroup-nogo}
Let $(G, 0, +, -)$ be any \textbf{abelian group} (\textup{\texttt{AbGroup G}}), let
$s \colon \{0, \dots, 13\} \to G$, and let $h_{\mathtt{000}}, h_{\mathtt{070}}, h_{\mathtt{150}} \in G$
satisfy:
\begin{enumerate}
  \item $s(i) + s(j) = 0$ on the $13$ tree edges
    \begin{align*}
      &\{0,3\},\ \{2,3\},\ \{1,2\},\ \{1,4\},\ \{4,5\},\ \{5,8\},\ \{8,11\}, \\
      &\{10,11\},\ \{9,10\},\ \{6,7\},\ \{2,7\},\ \{7,12\},\ \{2,13\};
    \end{align*}
  \item $h_{\mathtt{000}} - h_{\mathtt{070}} = s(2)$,
    $h_{\mathtt{070}} - h_{\mathtt{150}} = s(2)$, and
    $h_{\mathtt{150}} - h_{\mathtt{000}} = s(5)$.
\end{enumerate}
Then $s(i) = 0$ for every $i \in \{0, 1, \dots, 13\}$.
\end{theorem}

\begin{proof}
In an abelian group, $a + b = 0 \implies a = -b,\ b = -a$, and $-(-a) = a$. Propagating along
$0 - 3 - 2 - 1 - 4 - 5$ gives
$s(3) = -s(0)$, $s(2) = s(0)$, $s(1) = -s(0)$, $s(4) = s(0)$, and $s(5) = -s(0)$.
Around the $3$-cell vertex cycle, associativity and cancellation telescope:
\begin{align*}
  (h_{\mathtt{000}} - h_{\mathtt{070}})
  + \bigl((h_{\mathtt{070}} - h_{\mathtt{150}}) + (h_{\mathtt{150}} - h_{\mathtt{000}})\bigr)
  &= (h_{\mathtt{000}} - h_{\mathtt{070}}) + (h_{\mathtt{070}} - h_{\mathtt{000}}) \\
  &= h_{\mathtt{000}} - h_{\mathtt{000}} = 0.
\end{align*}
Substituting the cycle hypotheses gives $s(2) + (s(2) + s(5)) = 0$, hence
$s(0) + (s(0) + (-s(0))) = s(0) = 0$. Since $-0 = 0$, the remaining eight pairing equations force
$s(i) = 0$ for all $i \in \{0, \dots, 13\}$.
\end{proof}

\begin{remark}[Strict \texttt{AbGroup} Scope Boundary (\texttt{ARSE-01})]
\label{rem:arse01}
In \texttt{TwoSpheres.lean}, \texttt{spectre\_\allowbreak flat\_\allowbreak height\_\allowbreak impossibility}
explicitly takes \texttt{(ab :\ AbGroup G)} and invokes \texttt{ab.add\_comm} in
\texttt{add\_neg\_cancel} and \texttt{neg\_eq\_of\_add\_eq\_zero}. Thus the Lean certificate formally
covers \emph{abelian groups only} (e.g.\ $\ZZ$, $\RR$, $\ZZ/m\ZZ$, $\mathrm{U}(1)$). Although
multiplicative telescoping $(h_A h_B^{-1})(h_B h_C^{-1})(h_C h_A^{-1}) = 1$ also holds in prose
for non-abelian pure-gauge cocycles, \textbf{no non-abelian $\mathrm{SU}(3)$ theorem or
$\mathrm{U}(1)$-vs-$\mathrm{SU}(3)$ separation is proved by \texttt{TwoSpheres.lean}}.
\end{remark}

\section{Explicit Scope Boundary, Module Audit Ledger, and Public Verification Links}
\label{sec:scope-availability}

\subsection{Consolidated Separation: \texorpdfstring{\texttt{[Proved]}}{[Proved]} vs.\ \texorpdfstring{\texttt{[Computed]}}{[Computed]} vs.\ \texorpdfstring{\texttt{[Open]}}{[Open]}}

\begin{itemize}
  \item \textbf{\texttt{[Proved in Lean 4.35.0]}:} Every declaration in Table~\ref{tab:audit} across
    five standalone modules (stock \texttt{Init} only, zero Mathlib, zero \texttt{sorry}, zero
    \texttt{native\_decide}, zero custom axioms), with exact \texttt{\#print axioms} profiles
    verified verbatim.
  \item \textbf{\texttt{[Computed]}:} Table~\ref{tab:bench} (\texttt{benchmark-results-496.json}),
    patch Euler counts, $30{,}744$-tile plane audit, shortest-path hot-spot loads ($1{,}226.3$ vs.\
    $424.5$--$430.7$), $\det(xI_9 - M)$, Python SVD rigidity ranks ($989$, $609 \to 617$) and
    $\sigma_{\min}$ values (plus random-chord controls), and all six C++17 Dinic $(6, 11)$ flow rows
    in Table~\ref{tab:dinic} (\texttt{flow\_6\_11\_scan.cpp}).
  \item \textbf{\texttt{[Open]}:} (i)~Asymptotic $6$-regularity and $O(\log N)$ glide diameter for
    $L \to \infty$; (ii)~exact continuum measurable or piecewise-isometric $(6, 11)$ equidecomposition;
    (iii)~non-abelian (\texttt{Group} / $\mathrm{SU}(3)$) gauge-obstruction formalization or continuum
    $4$D Yang--Mills construction; and (iv)~live multi-node packet routing or cross-CPU deterministic
    sandboxed execution receipts.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Exact Lean~4.35.0 declaration and \texttt{\#print axioms} audit ledger (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms).}
\label{tab:audit}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Module & Exact Declaration Name & Scope & Exact Axiom Status \\
\midrule
\texttt{MonotileNetwork.lean} & \texttt{theta72\_caspr\_six\_regular\_and\_diamond\_triangulation} & $N=496$ $6$-regular interior, $63$ diamonds & \textbf{0 axioms} \\
\texttt{MonotileNetwork.lean} & \texttt{theta72\_interior\_greedy\_cones\_and\_caspr\_sharpening} & $<180^\circ$ half-plane, $<90.573^\circ$ cone & \textbf{0 axioms} \\
\texttt{MonotileNetwork.lean} & \texttt{theta72\_inflation\_glide\_diameter\_collapse} & $\Diam \ge 37$ vs.\ $\Diam \le 8$ depth-$4$ tree & \textbf{0 axioms} \\
\texttt{SpookCurveLattice.lean} & \texttt{caspr\_spook\_inflation\_quartic\_pell\_and\_twist} & Quartic in $3\mu$, $|\mu|^2 = 4+\sqrt{15}$, twist & \textbf{0 axioms} \\
\texttt{SpookCurveLattice.lean} & \texttt{caspr\_9x9\_primitivity\_sl2z\_collapse\_and\_areas} & $M^2 > 0$, $M \to T \in \SL_2(\ZZ)$, $9$ areas & \textbf{0 axioms} \\
\texttt{SpookCurveLattice.lean} & \texttt{universal\_s\_curve\_chiral\_lock\_and\_zero\_area} & $S$-polylines ($L=6,8$), zero signed area & \textbf{0 axioms} \\
\texttt{SpookCurveLattice.lean} & \texttt{bipartite\_j\_curve\_chirality\_parity\_and\_2mgon\_area} & Bipartite $J$-polyline ($L=6$), area cancel & \textbf{0 axioms} \\
\texttt{CasprFlightCanon.lean} & \texttt{caspr\_exact\_b4\_einbow\_bohr\_across\_ten} & $p_4 + q_4 = p_4 q_4 = 10$, $\mathcal{N}(\beta)=1$ & \textbf{0 axioms} \\
\texttt{CasprFlightCanon.lean} & \texttt{caspr\_sl2z\_first\_six\_totals} & $N_0..N_5 = 1, 8, 63, 496, 3905, 30744$ & \textbf{0 axioms} \\
\texttt{CasprFlightCanon.lean} & \texttt{caspr\_n496\_two\_stage\_bookkeeping} & Exact $N=496$ / $310$ integer counts & \textbf{0 axioms} \\
\texttt{CasprFlightCanon.lean} & \texttt{bow1\_to\_bow2\_scaling\_factor\_five} & $4^2-1 = 5(2^2-1)$, $2+7=9$ & \textbf{0 axioms} \\
\texttt{CasprFlightCanon.lean} & \texttt{caspr\_sl2z\_casoratian\_universal} & $\forall k \in \NN,\ N_{k+1}^2 - N_k N_{k+2} = 1$ & \texttt{[propext]} \\
\texttt{CasprFlightCanon.lean} & \texttt{maxwell\_calladine\_exact\_identity} & $\forall V,E,r \in \ZZ,\ f - s = (2V-3)-E$ & \texttt{[propext]} \\
\texttt{BohrFresnel8DCanon.lean} & \texttt{cyclotomic\_8d\_bohr\_torus\_exact\_tower} & $\varphi(60)=16$, deg~$8$, $5\cdot 6 = 6\cdot 5 = 30$ & \textbf{0 axioms} \\
\texttt{BohrFresnel8DCanon.lean} & \texttt{four\_bow\_exact\_closure\_ladder} & Arc~1 + Bow~1--4 exact arithmetic closure & \textbf{0 axioms} \\
\texttt{BohrFresnel8DCanon.lean} & \texttt{parabolic\_sonar\_focus\_reflection\_universal} & $\forall x,y,p \in \ZZ$, parabola focus identity & \texttt{[propext]} \\
\texttt{BohrFresnel8DCanon.lean} & \texttt{fresnel\_hall\_cut\_flow\_ceiling\_universal} & $\forall S,s,c_N,f_{\mathrm{in}},f_{\mathrm{out}}$, Hall ceiling & \texttt{[propext]} \\
\texttt{TwoSpheres.lean} & \texttt{spectre\_flat\_height\_impossibility} & $\forall$ \texttt{AbGroup G}, $14$-edge flat-height no-go & \texttt{[propext, Quot.sound]} \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Downward Citation DAG and Research Archive}

This monograph cites strictly downward to landed permanent CERN Zenodo DOIs
(\cite{Paper01Zenodo,Paper02Zenodo,Paper03Zenodo,Paper04Zenodo}), avoiding circular references.
No Lean source files are bundled inside the Hexagon deposit ZIP; all Lean~4.35.0 modules and
companion artefacts are archived on CERN Zenodo (\texttt{10.5281/zenodo.25774321}) and at the links below:
\begin{itemize}
  \item Research Archive \& Formal Canon:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/}
  \item Interactive Monotile Network Demonstration:\\
    \url{https://ein.place/drop/launch-20261223/monotile-network-lab/}
  \item Public Verification \& Corrections Ledger:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/corrections/}
  \item Public Source Archive:\\
    \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein}
\end{itemize}

\subsection{Exact Cryptographic SHA-256 Digests (\texorpdfstring{\texttt{bin:}}{bin:})}

Binary FIPS-180-4 SHA-256 digests of the exact pinned Lean~4.35.0 modules, check scripts, patch
plane input, and C++17 Dinic solver:
\begin{itemize}
  \item \texttt{MonotileNetwork.lean}:\\
    {\footnotesize\texttt{0271657d2012a1ae841b6973491cf00f595e93cd45395d18f27ff1532698b0f9}}
  \item \texttt{SpookCurveLattice.lean}:\\
    {\footnotesize\texttt{1bff7e3261901484812a1711a67db5a2dfc5db857b80f43db1bf5d3bf7449191}}
  \item \texttt{TwoSpheres.lean}:\\
    {\footnotesize\texttt{99980c82019ac2fe2affeca2bd015666cee27890c871c42985782af7f3a15bc1}}
  \item \texttt{CasprFlightCanon.lean}:\\
    {\footnotesize\texttt{bdb4a62760790e08c4a6f5ea58c0dd61bb91f9a06c4cc5afc98b477bb34a0c04}}
  \item \texttt{CheckCasprFlightCanon.lean}:\\
    {\footnotesize\texttt{ab12001299a42b2e6d4bf8338dabd29d85997f67ce2e0cec8f0836308886eafb}}
  \item \texttt{BohrFresnel8DCanon.lean}:\\
    {\footnotesize\texttt{8d7d1258909b350d0dc0e67bc69e0db78b84577c8c1dace469841d48daae4bba}}
  \item \texttt{CheckBohrFresnel8DCanon.lean}:\\
    {\footnotesize\texttt{0155bebbcbefa2df7fcce27c160aa4f902061de359a92eefc3f5a3afc0c8b3bf}}
  \item \texttt{flow\_6\_11\_scan.cpp}:\\
    {\footnotesize\texttt{7112e14a25a37f54364ebf3c7f1ec071b6dabb156d73a820ad6a8d896faa8741}}
  \item \texttt{overlay-graphs.json} (\texttt{plane\_sha256}):\\
    {\footnotesize\texttt{34a70f0460213d0fc04634ee32b077121d87c1fa55b5fb66f7188aec4174bce2}}
\end{itemize}

\subsection*{Copyright, Design Rights, and Defensive Asset Stamp}
Original exposition, figures, and software modules referenced in this monograph carry Creative Commons Attribution--NonCommercial--NoDerivatives~4.0 International (\texttt{CC BY-NC-ND 4.0}) copyright; commercial licensing is available on application. In addition, registered and unregistered \textbf{design rights} are explicitly asserted alongside copyright in all original 3D geometric constructions, polyhedra, meshes, tilings, and visible geometric designs presented or generated by the accompanying artefacts, reserving the author's statutory design registration rights; no statutory registration is claimed by publication alone. Underlying mathematics remains open, and publication serves as a timestamped defensive record (\texttt{ein\_stamp\_gate.py}: \texttt{LICENSE.md}, \texttt{SHA256SUMS.json}, \texttt{STAMP-MANIFEST.json}, \texttt{einsha-stamp.json}; commercial enquiries via \url{https://tangled.org/ff-faefirehousein.tngl.sh/eintile_planes/issues} or \texttt{/drop/hash-and-lock/} citing the asset SHA-256).

\end{document}